\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}

\allowdisplaybreaks[1]
\date{}

\newcommand{\Comp}{\mathcal C}
\newcommand{\sph}{\widehat{\C}}
\newcommand{\emp}{\varnothing}
\newcommand{\Sym}{\mathbin{\triangle}}

\newcommand{\1}{\mathbf 1}
\title[Pole sets of iterated divisor kernels]{Pole sets of iterated divisor kernels,\\ rational substitutions and twin-prime counts}
\hypersetup{pdfauthor={Rui Hao},pdftitle={Pole sets of iterated divisor kernels, rational substitutions and twin-prime counts}}
\author{Rui Hao}
\dedicatory{\upshape This is the sixth paper in the series \emph{Complex Geometry of Integers}.\\Shifting the divisor kernel by two links its poles to twin primes.}
\begin{document}
\begin{abstract}
We study finite compositions of a meromorphic divisor kernel with
nonconstant rational substitutions. After fixing representatives modulo
sign, the set of ordinary poles determines the entire sequence of
substitutions even after finitely many errors. Near a common pole of the two final arguments,
we classify the density of common poles of the compositions. A symmetric
difference of size $o(N/\log N)$ determines the final argument up to sign,
where $N$ is the sum of the two local pole counts. This scale is sharp.
For distinct prefixes the local number of common poles is
$O_{\varepsilon}(N^{\varepsilon})$ for every $\varepsilon>0$.
A logarithmic asymptotic gives a direct proof of the pairwise algebraic
independence needed for reconstruction. For a translation by two,
the discrepancy of the pole indicators contains an exact twin-prime
count. The leading asymptotic of the discrepancy holds independently
of the infinitude of twin primes.
\end{abstract}
\maketitle

\section{Introduction}
Let $\tau(n)$ be the number of positive divisors of $n$. Put
$\beta(1)=0$ and $\beta(n)=\tau(n)-2$ for $n\ge2$. We study
\begin{equation}\label{eq:B}
 B(z)=\sum_{n\ge2}\beta(n)\left(\frac1{z-n}+\frac1{z+n}\right),
 \qquad \Comp=\{\pm n:n\ge4\text{ composite}\}.
\end{equation}
The pairing gives normal convergence away from $\Comp$, since
$\sum_{n\ge2}\beta(n)n^{-2}=(\zeta(2)-1)^2$. In particular $B$ is odd
and its poles are simple with support $\Comp$. The same function is the
logarithmic derivative of
\[
 E(z)=\prod_{n\ge2}(1-z^2/n^2)^{\beta(n)}.
\]
A closely related product with exponents $\tau(n)$ occurs in the spectral
determinant of Egger and Steiner \cite[Section 11]{ES}. Removing the two
trivial divisors leaves precisely the composite support that enters our
counting arguments.

Choose a set $\mathcal A$ of representatives of the nonconstant rational
functions over $\C$ modulo $\rho\sim-\rho$. A word $w$ is a finite
sequence of letters in $\mathcal A$. The functions
\[
 F_\emp(z)=z,\qquad F_{v\rho}(z)=B(\rho(F_v(z)))
\]
read words from left to right. The choice of signs matters because $B$ is
odd. Changing the sign of one letter and precomposing the next by negation
leaves the final function unchanged. We use a fixed choice of representatives.

For each word let $P_w$ be the set of poles in its domain of meromorphy,
excluding singularities across which meromorphic continuation fails.
For a subset $S$ of the Riemann sphere $\sph$, write $S'$ for its set of
accumulation points and $S^{(j)}$ for the $j$th iterate of this operation.
All pole sets are unlabelled and counted without multiplicity.

\begin{theorem}\label{th:word}
For every nonempty word $w$, the least $j$ with $P_w^{(j)}=\emp$ is
$|w|+1$. If $P_w\Sym P_{\tilde w}$ is finite for nonempty words, then
$w=\tilde w$. In particular the maps $B\circ\rho$ generate a free
semigroup.
\end{theorem}

The local result used to prove the theorem concerns any two meromorphic
germs $g,h$ with a pole at $x=0$. In a fixed small punctured disc, let
$A_g(R)$ consist of the points with $R^{-1}\le|x|\le\delta$ and
$g(x)\in\Comp$. Similarly define $A_h(R)$. Set
\[
 N_g=\# A_g(R),\quad N=N_g+N_h,\quad
 I=\#(A_g(R)\cap A_h(R)),\quad D=N-2I.
\]
Thus $D$ counts the symmetric difference and $N$ counts shared points twice.

\begin{theorem}\label{th:local}
The limit of $D/N$ equals $1$ unless
\begin{equation}\label{eq:aff}
 h=(pg+b)/q,\qquad p,b\in\Z,\quad q\in\N,\quad p\ne0,\quad (p,q)=1.
\end{equation}
In this case the limit is $1-2/(q+|p|)$. If this limit vanishes, then
\[
 \lim_{R\to\infty}\frac{D\log N}{N}=
 \begin{cases}0&h=\pm g,\\
 1&h=\pm g+c,\quad c\in\Z\setminus\{0\}.
 \end{cases}
\]
In particular $D=o(N/\log N)$ determines the germ up to sign, and the
order of this error bound is sharp.
\end{theorem}

The proof of Theorem~\ref{th:word} combines this local rigidity with a
direct algebraic argument for pairs of compositions. We also prove
a bound for sparse intersections by an integer determinant in the spirit
of Bombieri and Pila \cite{BP}. This gives information about the
\emph{prefix}, the word obtained by dropping the final letter, even
when the proportion of common poles tends to zero. Section~\ref{sec:twins}
extracts the pair count for a translation by two and identifies the
corresponding local monodromy type. All these arguments are independent of
the differential independence theorem used in the final section.

\section{Counting ordinary poles locally}\label{sec:local}
Suppose $g(x)=a x^{-r}(1+O(x))$ with $r\ge1$ and $a\ne0$, and put
$X=|a|R^r$. A local coordinate $u$ with $g=u^{-r}$ exists by taking a
holomorphic $r$th root of a unit. For either sign and each sufficiently
large integer $n>0$, the equation $g=\pm n$ has $r$ distinct local
solutions. Their moduli in the original variable are
\[
 (|a|/n)^{1/r}\big(1+O(n^{-1/r})\big).
\]
Replacing the annular cutoff by $n\le X$ therefore costs
$O(1+X^{1-1/r})$ points. The outer radius affects just a bounded
initial range. The prime number theorem yields
\begin{equation}\label{eq:N}
 N_g=2r(\lfloor X\rfloor-\pi(X))+O(1+X^{1-1/r})\sim 2rX.
\end{equation}
Here $\pi(X)$ counts positive primes up to $X$. For a fixed positive
integer $c$ put
\[
 \pi_c(X)=\#\{p\le X:p,\ p+c\text{ are prime}\}.
\]
We use $\pi_c(X)=o(\pi(X))$. To see this, choose a finite set of primes
$\ell>2$ prime to $c$. Apart from finitely many exceptions a successful
prime $p$ avoids $-c$ among the reduced residues modulo each $\ell$.
The prime number theorem in fixed progressions \cite{Davenport} bounds
the upper relative density by $\prod_\ell(1-1/(\ell-1))$. This tends
to zero as the finite sets exhaust the allowed primes.

\begin{proof}[Proof of Theorem~\ref{th:local}]
If the pole orders differ, $I\le\min(N_g,N_h)=o(N)$ by \eqref{eq:N}.
Assume equal orders and $\limsup I/N>0$. Among the $2r$ branches
$u=\zeta n^{-1/r}$ with $\zeta^r=\epsilon=\pm1$, some branch contains a
set of positive upper density of integers $n$ with $g=\epsilon n$ and
$h\in\Comp$. This set contains infinitely many pairs $n,n+d$ with
one fixed positive gap $d$. Otherwise its successive gaps would tend to
infinity. Write $\alpha=\lim_{u\to0}h/g\ne0$. Along those pairs the
difference of the two values of $h$ tends to $\epsilon d\alpha$, by
termwise differencing of the convergent Laurent series. The difference
is integral, so the limit is an integer and is eventually attained.

The substitution $\phi(u)=u(1+\epsilon d u^r)^{-1/r}$ with unit factor
equal to one at zero implements this shift. The meromorphic germ
$h\circ\phi-h-\epsilon d\alpha$ vanishes along a sequence tending to
zero, hence vanishes identically. Since $g\circ\phi-g=\epsilon d$,
the germ $h-\alpha g$ is invariant under $\phi$. If its first nonconstant
Laurent term were $a_j u^j$, the difference under $\phi$ would lead
with $-a_jj\epsilon d\,u^{j+r}/r\ne0$. Thus $h=\alpha g+\gamma$.
Writing $\alpha=p/q$ in lowest terms, any one common point gives
$q\gamma\in\Z$. This proves the necessity of \eqref{eq:aff}.

Conversely, under \eqref{eq:aff} an integer value of $g$ makes $h$
integral in exactly one residue class modulo $q$. The conditions that
either value be prime up to sign remove $o(X)$ values, by counting the
primes up to a fixed multiple of $X$ and using injectivity of the
affine map. Consequently
\[
 I\sim 2rX/q,\qquad N_h\sim 2r|p|X/q.
\]
This proves the formula for $D/N$. It vanishes precisely when $q=|p|=1$.

The case $h=\pm g$ gives identical pole sets. If $h=\pm g+c$ with
$c\ne0$ integral, the discrepancy on each signed branch, up to the
cutoff error, counts integers $n$ for which exactly one of $n$ and
$n\pm |c|$ is prime. The finitely many small values affect the answer
by $O_c(1)$. The two possible directions differ by an endpoint error
of the same order. We obtain the more precise formula
\begin{equation}\label{eq:pair}
 D=4r\big(\pi(X)-\pi_{|c|}(X)\big)+O_{g,c,\delta}(1+X^{1-1/r}).
\end{equation}
Now $N\sim4rX$, and the relative density estimate above gives
$D\sim N/\log N$.
\end{proof}

\section{Recovering the sequence of rational maps}
\subsection{Values and domains}
We first record a property ensuring that every new layer of composition
has a nonempty singular set.
\begin{lemma}\label{lem:values}
Every value in $\sph$ is assumed by $B$ along a sequence tending to infinity.
\end{lemma}
\begin{proof}
The poles give the value infinity. On any interval between consecutive
positive composite poles, the paired fractions in \eqref{eq:B} have
strictly negative total derivative, and $B$ runs from $+\infty$ to
$-\infty$. This gives all real values.

Suppose $a\notin\R$ is assumed just finitely often. The same is true of
$\bar a$ by conjugation. With $E$ as above,
\[
 H=\frac{B-a}{B-\bar a}=\frac{E'-aE}{E'-\bar a E}
\]
has a finite zero and pole divisor on the plane. The estimate
$\beta(n)\le 2\sqrt n$ gives
$\log\max_{|z|\le t}|E(z)|=O(t^{3/2})$ for $t\ge2$.
Indeed the terms above $t$ contribute
$O(t^2\sum_{n>t}n^{-3/2})$, and for $n\le t$ the dyadic pieces give
$O(t^{3/2}\sum_{j\ge0}(j+1)2^{-3j/2})$. Cauchy's estimate gives the
same growth bound for $E'$. By Hadamard factorization of the two entire
functions in the quotient, cancelling common factors gives
$H=L\e^{Az+C}$ with $L$ rational. Hence $H'/H$ has a limit at positive
real infinity. But at each positive composite integer $n$ it equals
$(\bar a-a)/\beta(n)$ by the local expansion of $B$. For odd primes
$p$ the subsequences $n=p^2$ and $n=2p$ give denominators one and two.
This contradiction proves the lemma.
\end{proof}

Set $S_\emp=\emp$ and $U_v=\sph\setminus S_v$. For $w=v\rho$ put
\[
 g_w=\rho(F_v),\qquad
 T_w=\{z\in U_v:g_w(z)=\infty\},\qquad
 S_w=S_v\cup T_w.
\]
Then $T_w$ is closed and discrete in $U_v$. At each point of $T_w$,
$g_w$ covers all sufficiently large values in every small punctured
neighbourhood. Lemma~\ref{lem:values} implies that $F_w$ assumes each
sphere value infinitely often there. Starting with $F_\emp=z$, this
also proves by induction that $T_w\ne\emp$. Each $S_w$ is closed and
countable. The complement is connected, as a polygonal path between two
of its points can be chosen through an intermediate point avoiding a
countable union of lines in a plane chart.

We have the exact identities
\begin{equation}\label{eq:sets}
 P_w'=S_w,\qquad S_w'=S_v.
\end{equation}
Indeed $T_w$ has no accumulation in $U_v$. When $v$ is nonempty, each
point of $T_v$ is an accumulation point of $T_w$, by taking a pole value
of $\rho$ for $F_v$. Induction from the finite nonempty first deleted set
shows that $T_v$ is dense in $S_v$ and yields $S_w'=S_v$. Similarly
$P_w$ is discrete in $U_w$ and accumulates at every point of $T_w$.
This proves the first identity and maximality of $U_w$: a meromorphic
continuation through any deleted point would have accumulating poles.
The same polygonal-path argument applies inside a small disc at that
point. The length formula in Theorem~\ref{th:word} follows at once.

\subsection{A direct separation argument for two words}
The next argument uses only the leading logarithmic asymptotic of $B$.
It separates the reconstruction results from the simultaneous differential
independence question.

\begin{lemma}\label{lem:log}
If $g(x)=a x^{-r}(1+O(x))$ has a pole, then on any fixed ray
$x=t\e^{\ii\theta}$ on which the leading coefficient $a\e^{-\ii r\theta}$
is nonreal, there exist $A\ne0$, $C\in\C$ and $\eta>0$ such that
\[
 B(g(x))=A\log(1/t)+C+O(t^\eta)\qquad (t\downarrow0).
\]
\end{lemma}
\begin{proof}
Writing $\gamma$ for Euler's constant, Dirichlet's hyperbola argument
gives
\[
 \sum_{n\le u}\beta(n)=u\log u+(2\gamma-3)u+O(\sqrt u).
\]
Indeed, for $\tau(n)$ the sum is
$2\sum_{j\le\sqrt u}\lfloor u/j\rfloor-\lfloor\sqrt u\rfloor^2$.
Subtracting $2\lfloor u\rfloor$ and restoring the correction at $1$
gives the formula, which also holds for $0<u<1$ after enlarging the constant.
Put $K_z(u)=2z/(z^2-u^2)$. For $z=Rw$, $R=|z|$, with $w$ in a closed
arc away from the real axis, integration by parts gives
\[
 B(z)=\int_0^\infty K_z(u)(\log u+2\gamma-2)\,\dd u+O(R^{-1/2}).
\]
The error is bounded by a constant times
$\int_0^\infty\sqrt u\,Ru/(R^2+u^2)^2\,\dd u$.
Scaling $u=Rv$ writes the integral as
\[
 -\ii\pi\operatorname{sgn}(\Im w)\log R+
 \int_0^\infty K_w(v)(\log v+2\gamma-2)\,\dd v .
\]
Here $\int_0^\infty K_w(v)\,\dd v$ is $-\ii\pi$ in the upper half-plane
and $\ii\pi$ in the lower, by evaluation at $\pm\ii y$ and analytic
continuation. The remaining integral is holomorphic in either half-plane.
Along the chosen ray, $w$ tends to its nonreal limiting direction with
error $O(t)$ and $\log R=r\log(1/t)+\log|a|+O(t)$. This proves the claim
with $\eta=\min(1,r/2)$.
\end{proof}

\begin{proposition}\label{prop:pair}
For two distinct words $v,w$, allowing the empty word, $F_v,F_w$ are
algebraically independent over $\C$.
\end{proposition}
\begin{proof}
For the two words and their prefixes use common domains by depth.
Start with the sphere and at each step delete the poles of all arguments
at that depth. Their union is closed discrete in the preceding domain.
Each required pole set is nonempty: near a pole deleted in the preceding
step for the relevant parent, a punctured disc avoids the other deleted
points of that step and the parent assumes every value infinitely often.
These common domains are connected. Identities valid on ordinary open
sets persist on them.

If the lengths differ, at a pole of the argument of the longer word the
shorter function is meromorphic. A polynomial relation in the longer
function with coefficients polynomial in the shorter one has a nonzero
leading coefficient, since the shorter one is nonconstant. That
coefficient would have to vanish at infinitely many accumulating poles
of the longer function. Shrinking the disc to avoid poles of the
coefficients off its centre gives a contradiction.

For equal lengths write $v=v_0\rho$, $w=w_0\sigma$, with last arguments
$g,h$. Work by induction on length. If the pole sets of $g,h$ differ in
the preceding common domain, the same leading-coefficient argument
applies at an unshared pole. Otherwise take a common pole, choose a ray
as in Lemma~\ref{lem:log} for both arguments, and assume an irreducible
polynomial relation $P(B(g),B(h))=0$ over $\C$. With $L=\log(1/t)$,
\[
 P(A_1L+C_1,A_2L+C_2)=O\big(t^\eta (1+L)^{\deg P}\big)
\]
for some $\eta>0$, where $A_1A_2\ne0$. A polynomial in $L$ tending to
zero vanishes identically. Hence $P$ vanishes on an affine line, and
irreducibility makes it a scalar multiple of that line's equation.
The two functions have identical local pole sets, so
Theorem~\ref{th:local} gives $h=\pm g$ as germs and then on the common
domain. Distinct parents would now contradict the induction hypothesis
by the nonzero rational relation $\sigma(F_{w_0})=\pm\rho(F_{v_0})$.
For equal parents the open mapping theorem and our choice of letters
force $\sigma=\rho$, also a contradiction.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{th:word}]
A finite symmetric difference leaves the derived sets unchanged.
Equation~\eqref{eq:sets} gives equal lengths and identical sets $S_w$
and $S_{\tilde w}$, as well as identical preceding deleted sets.
At any common point of $T_w=T_{\tilde w}$ apply
Theorem~\ref{th:local} to the two last arguments. They agree up to
sign. Their outputs thus agree up to sign on an ordinary open set, which
forces equality of the words by Proposition~\ref{prop:pair}. That
proposition also gives freeness, since a functional identity between
different words is impossible.
\end{proof}

\section{Small intersections and common prefixes}
Suppose that two final arguments $g=\rho(F_v)$ and $h=\sigma(F_u)$
have a pole at a common point of their domains. Use a local coordinate
$x$ there, and count $I,N$ as in Section~\ref{sec:local}.

\begin{theorem}\label{th:sparse}
If $u\ne v$, then $I=O_\eps(N^\eps)$ for every $\eps>0$.
If $u=v$, let $C$ be the Zariski closure in $\C^2$ of the pair
$(\rho,\sigma)$ evaluated at a common variable. Then $I=O(\log N)$
unless $C$ has a birational polynomial parametrization
$(P(t),Q(t))$ over $\Q$ with both coordinates integral for at least one
rational $t$. In this exceptional case, with
$d=\max(\deg P,\deg Q)$, one has $I\sim cN^{1/d}$ for some $c>0$.
\end{theorem}

Consequently, common poles on any fixed positive power scale force
agreement of the prefixes. When $\liminf D\log N/N<1$, the local
theorem and Proposition~\ref{prop:pair} force agreement of the full words.
For an example with a common prefix take $g=z^2$, $h=z^2+z$ near
infinity, in the coordinate $1/z$. Both values are integral precisely
when $z$ is an integer, and both are composite for $|z|$ sufficiently
large on this set. Thus $I\sim2R$ and $N\sim8R^2$.

\subsection{The determinant bound}
Suppose $u\ne v$. By Proposition~\ref{prop:pair}, the germs $g,h$ are
algebraically independent over $\C$, since applying a nonconstant rational
function separately to either coordinate preserves transcendence degree.
Interchange them if necessary so that the pole order $r$ of $g$ is at
least that of $h$. On any one of the $2r$ branches from Section~\ref{sec:local},
$g=\pm n$ and $h$ is a convergent Laurent series in $n^{-1/r}$ of size
$O(n)$. Fix an integer $L\ge1$ and use the monomials $g^ih^j$, $i+j\le L$.
Write
\[
 M=\binom{L+2}{2},\qquad S=\sum_{k=0}^L k(k+1),\qquad D_0=M(M-1)/2.
\]
Constant column operations on these independent Laurent series give
leading terms $b_\nu n^{\lambda_\nu}$ with $b_\nu\ne0$, distinct
$\lambda_\nu$ and $\sum_\nu\lambda_\nu\le S$. Indeed eliminating repeated
leading exponents lowers their sum. Equivalently one may choose successive
pivots in a finite coefficient truncation of full rank, which exists by
finite dimensionality and independence.

For $Y\le n\le2Y$ set $t=n/Y$ and divide each new column by
$Y^{\lambda_\nu}$. The normalized functions converge in $C^M[1,2]$ to
$b_\nu t^{\lambda_\nu}$ by convergence of the Laurent series. Take $M$
distinct integers in an interval of length $\Delta=o(Y)$. Divide the
normalized value determinant by the Vandermonde product in their
$t$-coordinates. Newton divided differences turn its rows into divided
differences of orders $0,\ldots,M-1$. Along any subsequence on which the
coordinates converge to a common $t_0$, these rows converge to the
corresponding derivatives at $t_0$ divided by the respective factorials.
This follows by the simplex integral formula for divided differences,
applied to real and imaginary parts. The limiting Wronskian is a nonzero
constant times
\[
 t_0^{\sum\lambda_\nu-D_0}\prod_{\mu<\nu}(\lambda_\nu-\lambda_\mu).
\]
Compactness therefore gives nonvanishing and a uniform upper bound for
the quotient for large $Y$.

Restoring the factors and undoing the fixed column operations, the
original determinant is nonzero and bounded in absolute value by
$C_LY^S(\Delta/Y)^{D_0}$. At common poles its entries are integers.
Choose $L$ so large that $S/D_0<\min(1,\eps)$ and then take
$\Delta=\eta Y^{1-S/D_0}$ with $\eta>0$ small. The determinant would be a
nonzero integer of modulus less than one. Thus there are at most $M-1$
points per such interval. Summation over intervals, dyadic $Y$ up to
$O(N)$, and the finitely many branches proves the first assertion.

\subsection{The rational case}
Suppose $u=v$. By L\"uroth's theorem there is a rational function $t$
of the common input generating $\C(\rho,\sigma)$. The resulting
parametrization of $C$ is birational. Composing $t$ with $F_v$ gives
a nonconstant meromorphic germ at the point under consideration.
We may assume that $C$ contains infinitely many integral points, since a
fixed coordinate pair has boundedly many local preimages.

In this case the curve and a birational parametrization are defined over
$\Q$. Here are details of descent. If its irreducible equation has degree
$k$, the polynomials of degree at most $k$ vanishing at all the given
integer points form a line. Indeed substitution of the parameter gives
a rational function with infinitely many zeros. The line is the kernel
of rational linear conditions and hence has a rational generator.
The birational map from the parameter sphere to the projective closure
is its normalization. Choose three distinct smooth integral points and
normalize their unique preimages to $0,1,\infty$. Applying any automorphism
of $\C$ fixing $\Q$ gives another such parametrization. The two differ by
an automorphism of the parameter sphere fixing three points and thus
coincide. Normalized coefficients belong to $\Q$, the fixed field of all
these automorphisms. The same uniqueness applies to the rational inverse
in the function field, so all but finitely many integral points have
rational parameters.

Write the coordinates as $A(s,t)/C_0(s,t)$ and $B_0(s,t)/C_0(s,t)$,
using integral binary forms of degree $k_0$ with no common projective
zero. Take a primitive integer pair $(s,t)$ and $H=\max(|s|,|t|)$.
For the integral points counted here,
\begin{equation}\label{eq:height}
 0<|C_0(s,t)|\ll1,\qquad H\ll N^{1/k_0}.
\end{equation}
In each affine chart a polynomial B\'ezout identity for the three forms,
after clearing denominators and homogenizing, shows that their common
divisor divides a fixed integer times a power of one coordinate.
Using both charts and primitivity bounds the common divisor. Integrality
then gives the first estimate. On the boundary of the unit square
$\max(|s|,|t|)=1$ the maximum absolute value of the forms has a positive
minimum. The second estimate follows by homogeneity and $|g|,|h|\ll N$
on the annulus, using \eqref{eq:N}.

If $C_0$ has two or more distinct projective roots, consider
$H_0\le H<2H_0$. The allowed directions lie within
$O(H_0^{-k_0/e})$ of a real root of multiplicity $e$, by
\eqref{eq:height} in bounded slope charts. A root of multiplicity
$e>k_0/2$ must be rational by conjugacy. Other rational directions have
distance at least a constant times $H_0^{-1}$ from it, while $e<k_0$.
Thus that root contributes no directions for large $H_0$.
For $e\le k_0/2$ the spacing of distinct reduced rational directions
is $\gg H_0^{-2}$, leaving only boundedly many per dyadic range.
There are $O(\log N)$ ranges. The local degree of the parameter germ
bounds the multiplicity of each preimage. This proves the logarithmic bound.

If $C_0$ has one projective root, it is rational. Send it to infinity
by a rational fractional linear transformation. The coordinates become
polynomials $P(t),Q(t)$, both nonconstant. The absence of a rational
parameter giving two integers leaves only finitely many exceptional
points. Otherwise the rational root theorem applied to $P(t)-n$ after
clearing denominators shows that all parameter denominators divide one
fixed integer $L_0$. Put $s=L_0t$ and denote the new polynomials by
$\widetilde P,\widetilde Q$. The integers $s$ giving integral pairs
are a nonempty union of residue classes of some fixed modulus, of
density $\delta_0>0$.

Requiring both absolute values to be composite preserves this density.
On each allowed progression, outside finitely many primes, every prime
splitting completely in a common splitting field supplies a root of
each of the two resulting polynomials modulo that prime. The sum of
the reciprocals of these primes diverges by the Chebotarev density
theorem \cite{Neukirch}. For either polynomial, avoiding one root class
for each prime in a finite subset leaves upper density at most the
product of $1-1/p$ over that subset. Inputs giving one of these primes
up to sign form a finite exceptional set. Exhaustion shows that prime
values have density zero on both half-lines.

Finally the local parameter $s(x)$ has a pole, say
$s(x)=\lambda x^{-e}(1+O(x))$. Put $d=\max(\deg P,\deg Q)$.
Let $A_0$ be the sum of the absolute leading coefficients of those of
$\widetilde P,\widetilde Q$ of degree $d$. The count underlying
\eqref{eq:N} now gives
\[
 I\sim 2e\delta_0|\lambda|R^e,\qquad
 N\sim 2ed A_0|\lambda|^d R^{ed}.
\]
In particular $c=2e\delta_0/(2ed A_0)^{1/d}>0$. This finishes the
proof of Theorem~\ref{th:sparse}.

\section{Translation by two and the prime-pair remainder}\label{sec:twins}
For $X\ge2$ let $E_2(X)$ be the number of integers $2\le n\le X$
at which exactly one of $B(z)$ and $B(z+2)$ has a pole. On these integers
the two pole indicators are $1-\1_{\mathbb P}(n)$ and
$1-\1_{\mathbb P}(n+2)$, where $\mathbb P$ denotes the primes.
Consequently
\begin{equation}\label{eq:twin}
 E_2(X)=\pi(X)+\pi(X+2)-2-2\pi_2(X).
\end{equation}
The constant two removes $2$ and $3$ from the second prime count.
For example $E_2(10)=3$, from $n=2,7,9$. The simultaneous regular
points on this integer segment are $3$ and $5$, giving $\pi_2(10)=2$.

There is a useful distinction between two scales. Theorem~\ref{th:local}
detects the translation by a discrepancy of order $N/\log N$.
The residual discrepancy after subtracting the individual prime counts
records a smaller term. For $h=\pm g+2$, \eqref{eq:pair} gives
\[
 \pi(X)-\frac{D}{4r}=\pi_2(X)+O_{g,\delta}(1+X^{1-1/r}).
\]
For each fixed $r$ the error is $o(X/(\log X)^A)$ for every fixed
$A>0$. Thus a main term on the scale $X/(\log X)^2$ for either side
would immediately give the same main term for the other. For $r=1$ the
error is bounded. For $r>1$ this estimate alone cannot transfer
unboundedness of the left side to $\pi_2(X)$. At the original
integer scale \eqref{eq:twin} is exact. Infinitely many twin primes are
equivalent to unboundedness of
$\pi(X)+\pi(X+2)-2-E_2(X)$. The leading discrepancy estimate alone
does not imply this unboundedness.

\subsection{A monodromy interpretation}
Fix $D_*\ge8$, let $M=\operatorname{lcm}(1,\dots,D_*)$, and for an
integer shift $h\ge1$ set $A(z)=(\pi/M)\cot(\pi(z-1)/M)$. Consider
the system on $\C\setminus\Z$
\begin{equation}\label{eq:ode}
 2\pi\ii Y'=
 \begin{pmatrix}
 0&A(z)&0\\
 0&-B(z-h)&B(z)\\
 0&0&-B(z-h)-B(z+h)
 \end{pmatrix}Y.
\end{equation}
Let $H_m$ be the conjugacy class of positive local monodromy around
$m\in\Z$. Write $J_k(\lambda)$ for a Jordan block of size $k$.
For $m-h\ge2$, set $a=\beta(m-h)$, $b=\beta(m)$ and $c=\beta(m+h)$.
The residue of the right-hand matrix in \eqref{eq:ode} is
\[
 R_m=\begin{pmatrix}0&\1_{m\equiv1\bmod M}&0\\0&-a&b\\0&0&-a-c\end{pmatrix}.
\]
Then $H_m$ is represented by $\exp(R_m)$. Indeed, with $x=z-m$ the
coefficient after division by $2\pi\ii$ has the form $L/x+G(x)$,
$L=R_m/(2\pi\ii)$, $G$ holomorphic. The gauge
$P=I+\sum_{j\ge1}P_jx^j$ taking this system to $L/x$ is obtained by
\[
 (jI-\operatorname{ad}_L)P_j=\sum_{k=0}^{j-1}G_kP_{j-1-k}.
\]
The eigenvalue differences of $L$ are purely imaginary, so all the
inverses exist and have norms at most $C/j$. A scalar majorant with
initial value one and derivative $C(\sum_k\|G_k\|x^k)$ times itself
gives convergence.

\begin{proposition}\label{prop:mono}
For $h=1$ and $n\ge2$ we have
\[
 H_{n+1}\sim J_2(1)\oplus J_1(1)
  \quad\Longleftrightarrow\quad n,\ n+2\text{ are prime}.
\]
Exactly $\pi_2(X)$ of the integer locations $n+1$ with $2\le n\le X$
have this local monodromy type.
\end{proposition}
\begin{proof}
The three eigenvalues are $1,\e^{-a},\e^{-a-c}$. All equal one exactly
when both endpoints are prime. Then $n$ is odd and $n+1\ge4$ is even.
As $M$ is even, $n+1\not\equiv1\bmod M$ and the only nonzero entry of
$R_{n+1}$ is $b>0$ in position $(2,3)$. Its exponential has the stated
Jordan type.
\end{proof}

A different test uses only $m\equiv1\bmod M$ with $m>D_*^2+D_*$
and allows $1\le h<D_*^2$. Here $H_m\sim J_3(1)$ precisely when both
endpoints are prime and the centre is composite, since then
$R_m^2=bE_{13}\ne0$ and $R_m^3=0$, where $E_{13}$ is a matrix unit.
In this case both endpoints are primes greater than $D_*$, so
$\gcd(m\pm h,M)=\gcd(1\pm h,M)=1$.
The cases $h=1,2$ are excluded. As $1<h-1<h+1\le D_*^2$, these
coprimalities force $h-1$ and $h+1$ to be primes greater than $D_*$.
Such size-three blocks at unbounded $D_*$ would give unbounded twin
primes. The converse would require additional simultaneous primality
conditions on $m\pm h$. Proposition~\ref{prop:mono} uses all marked
integer locations and imposes no such condition on a second pair.

\section{Joint differential independence of words}
For clarity we state explicitly the additional input for this section.
The surface theorem of the companion paper \cite[Theorem 1.2]{Pullbacks}
says that if $X$ is a connected Riemann surface with a nonconstant
meromorphic coordinate function $z$, and finitely many nonconstant
meromorphic functions $g_i$ on $X$ each have a pole there and are
pairwise distinct up to sign, then the $B(g_i)$ are jointly
differentially algebraically independent over the field of meromorphic
functions on $X$ for the derivation $\dd/\dd z$. They are considered
on the complement of the poles of the arguments.

\begin{corollary}\label{cor:joint}
All the indexed functions $(\dd/\dd z)^j F_w$ for nonempty $w$ and
$j\ge0$ are algebraically independent over $\C(z)$ on common ordinary
open sets.
\end{corollary}
\begin{proof}
Include all prefixes of the finitely many words occurring in a putative
relation. Use the connected common domains constructed in
Proposition~\ref{prop:pair}. At each depth every argument has a pole
in the preceding domain. Two arguments cannot agree up to sign, by
Proposition~\ref{prop:pair} for distinct parents and by the choice of
representatives for a common parent. The surface theorem applies at
this depth over the field of meromorphic functions on the preceding
domain. This field contains every earlier function and all its
derivatives. Starting with the sphere, induction proves the assertion.
\end{proof}

\newpage
\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on recovering rational substitutions from pole sets and on the relation between translated pole sets and twin-prime counts.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, checks, organization and preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}